\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{pdftitle={Discrete Multiplier Sequences of Infinite Support and a Finite Counterexample},pdfauthor={Christopher D. Long},pdfkeywords={multiplier sequences, falling factorials, interlacing, finite differences}}
\allowdisplaybreaks
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\newcommand{\HH}{\mathcal H}
\newcommand{\xx}[1]{(x)_{#1}}
\newcommand{\dd}{\Delta}
\title{Discrete Multiplier Sequences of Infinite Support and a Finite Counterexample}
\author{Christopher D. Long}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study diagonal operators in the falling factorial basis that preserve polynomials with nonnegative real zeros separated by at least one. For sequences of infinite support with a positive entry, preservation is equivalent to being a nonnegative, nondecreasing classical multiplier sequence. The proof uses interlacing under insertion and deletion of linear factors. For positive $A,B,C$, the sequence $(A,B,C,0,\ldots)$ is a discrete multiplier sequence exactly when $B\ge 2A$ and $B^2\ge 2AC$. Thus $(1,2,1,0,\ldots)$ disproves Conjecture 1 of Brändén, Krasikov and Shapiro as stated.
\end{abstract}
\par\medskip
\section{The discrete multiplier problem}
Write $\HH$ for the zero polynomial and the real polynomials whose roots are
real, nonnegative and spaced at least one unit apart. Constants are allowed.
Use the falling factorials $\xx0=1$ and $\xx n=x(x-1)\cdots(x-n+1)$.
For a real sequence $\alpha=(\alpha_0,\alpha_1,\ldots)$, define
\[
 T_\alpha\xx n=\alpha_n\xx n,\qquad
 M_\alpha x^n=\alpha_n x^n,\qquad
 \Phi_\alpha(z)=\sum_{n\ge0}\alpha_n\frac{z^n}{n!}.
\]
A \emph{discrete multiplier sequence} has $T_\alpha\HH\subseteq\HH$.
A \emph{classical multiplier sequence} has $M_\alpha$ preserving real-rootedness,
allowing zero.

\begin{thm}\label{main}
Suppose $\alpha$ has infinitely many nonzero entries and some entry is positive.
The following conditions are equivalent.
\begin{enumerate}
\item[$\rm(i)$] $\alpha$ is a discrete multiplier sequence.
\item[$\rm(ii)$] $\alpha$ is a classical multiplier sequence and
$0\le\alpha_0\le\alpha_1\le\cdots$.
\item[$\rm(iii)$] For $C>0$, an integer $r\ge0$, $a\ge1$, and $u_j\ge0$
with $\sum_j u_j<\infty$, one has
\[
 \Phi_\alpha(z)=C z^r e^{az}\prod_j(1+u_j z).
\]
\end{enumerate}
\end{thm}

Br\"and\'en, Krasikov and Shapiro proved the necessity in~\cite[Propositions 6 and 12]{BKS}
and asked for the equivalence of (i) and (ii) for sequences with at least
three nonzero entries. Theorem~\ref{finite} shows why that formulation
of their Conjecture~1 fails. For infinite support the crucial step is an
interlacing relation that survives the insertion of each linear factor.

The finite-difference convolution theorem of Leake and Ryder \cite{LR}
answers a different question in \cite{BKS}, concerning constant-coefficient
difference operators. Here the operator acts diagonally on falling factorials.

The display in \cite[p.~4835]{BKS} starts at $\alpha_1$.
For infinite support this is equivalent to (ii) under the classical multiplier hypothesis.
Indeed the classical P\'olya--Schur sign criterion \cite{PS}, as stated in \cite[Theorem 4]{BKS}, excludes a negative first term when the tail is positive. If $\alpha_0>0$, the polynomials $M_\alpha(1+z)^n$ have only nonpositive roots, hence $\alpha_1>0$ for infinite support. The quadratic test then gives $\alpha_1^2\ge\alpha_0\alpha_2\ge\alpha_0\alpha_1$.

\section{Two necessary tests}

For (i), consider $\prod_{j=0}^{n-1}(x-1-jh)$ with $h>0$ in the basis
$h^k(x/h)_k$. Rescaling $x$ gives an operator diagonal in this basis
with eigenvalues $\alpha_k$ that preserves nonnegative roots of spacing
at least $h$. As $h\downarrow0$ the basis tends to $x^k$, so
$M_\alpha(x-1)^n$ has only nonnegative roots, or vanishes.
Throughout, coefficient limits in bounded degree preserve the
stated root restrictions by continuity of the finite roots, even if some
roots escape to infinity.

Consequently the polynomials
\[
 J_n(z)=\sum_{k=0}^{n}\binom nk\alpha_k z^k
\]
have only nonpositive roots whenever nonzero. Their nonzero coefficients
have one sign and occupy consecutive indices, by factorization.
Taking $n$ arbitrarily large proves $\alpha_k>0$ for all $k\ge r$,
where $r$ is the first nonzero index.

For $m\ge r$ and $b>0$ apply $T_\alpha$ to
$\xx m(x-m-b)_2$. After removing $\xx m$ and writing $y=x-m$ the result is
\[
 \alpha_{m+2}y(y-1)-2b\alpha_{m+1}y+b(b+1)\alpha_m.
\]
Its discriminant is at least $\alpha_{m+2}^2$ by the mesh condition.
Subtracting this square, dividing by $4b$, and letting $b\downarrow0$
gives $\alpha_{m+1}\ge\alpha_m$.

Under (ii), the same conclusions about $J_n$ and the coefficients
follow directly by applying $M_\alpha$ to $(1+z)^n$.
We now derive (iii) in either case.

\section{The exponential factor}

For $n\ge\max(1,r)$ factor
\[
 J_n(z/n)=C_n z^r\prod_{j\ge1}(1+u_{n,j}z),
 \qquad C_n=\binom nr n^{-r}\alpha_r\longrightarrow C=\alpha_r/r!.
\]
Order the $u_{n,j}$ nonincreasingly, padding with zeros.
Their sum tends to $s=\alpha_{r+1}/((r+1)\alpha_r)$ by comparing
coefficients. Along a subsequence $u_{n,j}\to u_j$ for every $j$, with
$\sum_j u_j\le s$. The products converge locally uniformly to
\[
 e^{az}\prod_j(1+u_j z),\qquad a=s-\sum_j u_j.
\]
Indeed, if $\sum_j u_{n,j}\le K$, then $\sum_{j>q}u_{n,j}^2\le K^2/(q+1)$.
On each fixed disk the logarithm of the tail differs from
$z\sum_{j>q}u_{n,j}$ by $O(1/q)$ uniformly for large $q$, by the power
series of $\log(1+w)$. Take $n\to\infty$ and then $q\to\infty$.
Coefficient comparison identifies the entire limit of $J_n(z/n)$
with $\Phi_\alpha$.

For $x>0$ the product satisfies
$\sum_j\log(1+u_jx)=o(x)$ by dominated convergence after division by $x$.
Thus $\log\Phi_\alpha(x)/x\to a$. Monotonicity gives
$\Phi_\alpha(x)\ge\alpha_r\sum_{k\ge r}x^k/k!$, forcing $a\ge1$.

\paragraph{The classical implication.}
Under (iii), write $\Phi_\alpha=e^z P$. The coefficients of
$\Phi_\alpha'-\Phi_\alpha=e^zP'$ are nonnegative, so
$\alpha_{n+1}\ge\alpha_n$. To prove the multiplier property, approximate
$\Phi_\alpha$ by finite products of nonnegative linear factors using
$(1+az/N)^N$, truncation and $(z+\varepsilon)^r$.
For a product $\prod_j(1+u_jz)$ its classical multiplier applied to $p$
is
\[
 \left.\prod_j(1+u_j z\,\partial_w)p(w)\right|_{w=0},
\]
as one checks on the monomials. For a nonzero real-rooted $p$ and
$\operatorname{Im}z>0$, each factor preserves nonvanishing for
$\operatorname{Im}w>0$. Indeed, the logarithmic derivative of a polynomial
with all roots in the closed lower half-plane has nonpositive imaginary
part in the open upper half-plane, whereas $-1/(u_jz)$ has positive imaginary part for $u_j>0$.
Set $w=i\varepsilon$ and pass to $w=0$ by continuity of roots.
Real coefficients exclude nonreal zeros. Constant factors and limits
now give (ii).

\section{Interlacing under insertion and deletion}

Set $\dd p(x)=p(x+1)-p(x)$. If $p\in\HH$ has ordered roots
$r_1,\ldots,r_n$ and $n\ge2$, then the ordered roots $t_i$ of $\dd p$
satisfy
\begin{equation}\label{gap}
 r_i\le t_i\le r_{i+1}-1\qquad(1\le i<n).
\end{equation}
Indeed the values of $\dd p$ at the two endpoints have opposite weak signs,
since $p$ has constant sign in the open gap. A collapsed interval gives
a root directly. These disjoint intervals account for the degree and
also show $\dd p\in\HH$.

For a finite list $U$ of positive numbers, let $T_U$ have generating function
$e^z\prod_{u\in U}(1+uz)$. Indices in a list distinguish repeated values.
For a chosen occurrence $u$ put $V=U\setminus\{u\}$.
We use two identities, valid for all polynomials $p,g$ and real $c$,
\begin{align}
 (T_U p)(x)&=(T_V p)(x)+u x\,(T_V\dd p)(x-1),\label{insert}\\
 (T_U((x-c)g))(x)&=(x-c)(T_U g)(x)
     + x\sum_{u\in U}u\,(T_{U\setminus\{u\}}g)(x-1).\label{delete}
\end{align}
The first identity follows on $\xx k$ from $\dd\xx k=k\xx{k-1}$
and multiplication of the generating function by $1+uz$. For the
second use $x\xx k=\xx{k+1}+k\xx k$ and compare coefficients after
differentiating the generating function and subtracting it.

\begin{lem}\label{invariant}
Each $T_U$ maps $\HH$ into $\HH$ and preserves degrees.
For every nonconstant $p\in\HH$, the roots $r_i$ of $T_U p$
and $t_i$ of $T_U\dd p$ satisfy~\eqref{gap}.
Furthermore the ordered roots of $T_U p$ are nondecreasing functions
of the ordered roots of $p$ in the coordinatewise order.
\end{lem}
\begin{proof}
All diagonal entries are positive. Assume positive leading coefficients,
since scaling does not change roots. Induct on the list length,
the empty list following from~\eqref{gap} for the identity operator.
Assume the conclusions for shorter lists in every degree.

\smallskip\noindent
\emph{Insertion.}
Write $h_i$ for the roots of $T_V p$ and $s_i$ for those of $T_V\dd p$.
By induction $h_i\le s_i\le h_{i+1}-1$.
The other summand in~\eqref{insert} has roots $b_1=0$,
$b_i=1+s_{i-1}$ for $2\le i\le n$. Thus
\[
 b_i\le h_i\quad(1\le i\le n),\qquad h_i+1\le b_{i+1}\quad(i<n).
\]
The sum has a root $r_i$ in every $[b_i,h_i]$ by endpoint signs,
including common endpoints. This proves preservation of $\HH$ and gives
\begin{equation}\label{move}
 r_i\le h_i\quad(1\le i\le n),\qquad
 r_{i+1}\ge1+s_i\ge1+h_i\quad(i<n).
\end{equation}
Applying the first bound to $\dd p$ yields $t_i\le s_i\le r_{i+1}-1$,
which proves the upper half of~\eqref{gap}.

\noindent
\emph{Deletion.}
Take $g\in\HH$ of degree $d\ge1$. Put $G=T_U g$, with roots
$y_1<\cdots<y_d$, and write $H_u=T_{U\setminus\{u\}}g$ with roots
$h_{u,i}$. By~\eqref{move}, for each occurrence $u$ we have
\[
 y_i\le h_{u,i}\quad(1\le i\le d),\qquad 1+h_{u,i}\le y_{i+1}\quad(i<d).
\]
Consequently the roots of $K_u(x)=xH_u(x-1)$ surround those of $G$,
\[
 0\le y_1\le 1+h_{u,1}\le y_2\le\cdots\le y_d\le1+h_{u,d}.
\]
In particular $K_u(y_i)/G'(y_i)\le0$, by counting roots above $y_i$.
Dividing~\eqref{delete} by $G$ gives a partial fraction expansion
\begin{equation}\label{secular}
 \frac{(T_U((x-c)g))(x)}{G(x)}
   =A x+B-c-\sum_{i=1}^d\frac{w_i}{x-y_i},
   \qquad A>0,\quad w_i\ge0.
\end{equation}
Here $A,B,w_i$ are independent of $c$, and $A>0$ follows from the
leading coefficients.

For strictly positive $w_i$ the right side is strictly increasing
from $-\infty$ to $+\infty$ in each interval cut out by the poles.
Its $d+1$ zeros surround the $y_i$ and each increases with $c$.
Replace $w_i$ by $w_i+\varepsilon$, multiply by $G$, and let
$\varepsilon\downarrow0$. Continuity gives weak interlacing and
monotonicity for the numerator of~\eqref{secular}, including any
common roots. For constant $g$ the same conclusion follows from a
linear polynomial.

Thus moving one root to the right moves every ordered output root
weakly to the right. Given two coordinatewise ordered input lists
of the same length in $\HH$, change the roots from largest to smallest.
All intermediate lists stay in $\HH$, proving the claimed monotonicity.

\smallskip\noindent
\emph{Closing the induction.}
For $p$ of degree $n\ge2$ delete its largest root $c$, writing
$p=(x-c)g$. Interlacing from~\eqref{secular} gives $r_i\le y_i$.
The ordinary difference bound~\eqref{gap} on the input says that
each root of $g$ is at most the corresponding root of $\dd p$.
Applying the monotonicity just proved in degree $n-1$ gives
$y_i\le t_i$. This proves $r_i\le t_i$ and completes the induction.
\end{proof}

\paragraph{Completion of Theorem~\ref{main}.}
In (iii), approximate $e^{(a-1)z}$ by $(1+(a-1)z/N)^N$,
truncate the infinite product and replace $z^r$ by $(z+1/N)^r$.
The resulting generating functions, including the factor $e^z$,
after omission of trivial factors are positive constants times those of Lemma~\ref{invariant}.
Their coefficients converge in each degree, hence the images of
every fixed polynomial converge coefficientwise. Closedness of
$\HH$ in bounded degree proves (i).
\hfill$\square$

\section{The first finite exception}

\begin{thm}\label{finite}
For $A,B,C>0$, the sequence $(A,B,C,0,0,\ldots)$ is a discrete
multiplier sequence if and only if
\[
 B\ge2A,\qquad B^2\ge2AC.
\]
In particular $(1,2,1,0,0,\ldots)$ disproves Conjecture~1
of~\cite[p.~4835]{BKS} as stated.
\end{thm}

\begin{proof}
By translation to the right through an arbitrarily small distance
and passage to a limit, it suffices to test inputs with strictly
positive roots. Normalize $p(0)=1$ and put
\[
 r=1-p(1),\qquad s=\tfrac12(1-2p(1)+p(2)).
\]
Both are nonnegative. Indeed the forward difference lowers the
degree by one, preserves the sign of the leading coefficient and
keeps all roots positive by~\eqref{gap}. Thus the successive
nonzero differences at zero alternate in sign, starting with $p(0)$.
The first three falling factorial coefficients are $1,-r,s$, so
the image is $A-Brx+Csx(x-1)$.

For $s>0$ the sum and product of its roots are positive.
The discriminant must be at least $(Cs)^2$ for the desired spacing,
giving the equivalent condition
\begin{equation}\label{quad}
 ACs\le \tfrac14 B^2 r^2+\tfrac12 BCrs .
\end{equation}
For $s=0$ the image always belongs to $\HH$ and~\eqref{quad} holds.

Assume both inequalities of the theorem. If $r\ge1$ the last term
of~\eqref{quad} suffices. If $r<1$, positivity of $p(1)$ rules out
any root in $(0,1]$ by the mesh condition. If a root lies in $(1,2]$,
then $p(2)\le0$. Otherwise, multiplying $1-2/t\le(1-1/t)^2$ over
the roots $t>2$ gives $p(2)\le p(1)^2$. In both cases
$s\le r^2/2$, which proves~\eqref{quad}.

Conversely, the first test of Section~2 works in finite support
as well. For each $n\ge2$ the polynomial
$A+nBz+\binom n2 Cz^2$ has real roots. Its discriminant gives
$B^2\ge2(1-1/n)AC$, and we let $n\to\infty$.

Finally fix $N\ge3$ and use the polynomial normalized at zero with roots
\[
 \varepsilon,\quad 1+\varepsilon,\quad 3,4,\ldots,N
 \qquad(0<\varepsilon<1).
\]
Here $p(1)\to-2/N$ and $p(2)\to+\infty$ as
$\varepsilon\downarrow0$, by multiplying the factors $1-x/t$.
Divide~\eqref{quad} by $Cs$ and pass to the limit to obtain
$A\le B(1+2/N)/2$. Letting $N\to\infty$ gives the claim.
\end{proof}

\smallskip
\noindent\textit{AI assistance.} ChatGPT assisted with proof development, literature searches, computational checks and writing.


\begin{thebibliography}{99}
\small
\bibitem{BKS}
P.~Br\"and\'en, I.~Krasikov and B.~Shapiro,
\emph{Elements of P\'olya--Schur theory in the finite difference setting},
Proc. Amer. Math. Soc. \textbf{144} (2016), no.~11, 4831--4843.
\href{https://doi.org/10.1090/proc/13115}{DOI 10.1090/proc/13115}.
\bibitem{LR} J. Leake and N. Ryder,
\href{https://doi.org/10.1016/j.aim.2020.107334}{Connecting the $q$-multiplicative convolution and the finite difference convolution},
Adv. Math. \textbf{374} (2020), 107334.
\bibitem{PS} G. P\'olya and I. Schur,
\href{https://doi.org/10.1515/crll.1914.144.89}{\"Uber zwei Arten von Faktorenfolgen in der Theorie der algebraischen Gleichungen},
J. Reine Angew. Math. \textbf{144} (1914), 89--113.
\end{thebibliography}
\end{document}